\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern,needspace,placeins}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{hyperref}
\definecolor{inkblue}{HTML}{184F60}
\definecolor{spoke}{HTML}{91501C}
\definecolor{ordinary}{HTML}{657078}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Tournament scheduling with absences and the cost of changing vertex colors},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Tournament scheduling, edge coloring and prescribed vertex colors},
  pdfkeywords={absence index, online edge coloring, total coloring, kernel-perfect orientation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\OL}{\mathrm{OL}}
\newcommand{\Abs}{\chi^{t}}
\newcommand{\On}{\chi^{t}_{\OL}}
\newcommand{\F}{\mathbb{F}}
\newtheorem{corollary}{Corollary}[section]
\newtheorem{proposition}{Proposition}[section]
\setlist[enumerate]{itemsep=.25em,topsep=.35em,leftmargin=*}
\title{Tournament scheduling with absences\\and the cost of changing vertex colors}
\author{Qian Peng\thanks{Corresponding author.
  \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 14, 2026}

\begin{document}
\maketitle
\begin{abstract}
Each player may miss at most \(t\) rounds of a tournament, and each round is a matching.
For every \(t\ge1\) and \(d\ge2t+1\) we construct connected \(d\)-regular graphs of arbitrarily large girth on which \(d+2t+1\) rounds are necessary even with advance notice and sufficient even with adaptive absences. Thus these Class~2 graphs violate Schauz's offline prediction and attain his online bound.
For \(d\ge4t+1\) adjacent players can have disjoint absence sets in the lower bound.
At the two boundary degrees the obstruction comes from games joining blocks, even though each block separately fits in \(d+2t\) rounds.
For our prescription with three pairwise disjoint absence sets, a capacitated matching gives the minimum number of individual absences that must be moved to save the extra round.
For \(t=1\) this is the cost of extending a vertex coloring to a total coloring, measured in changed vertices.
At every fixed \(d\ge5\) there are connected regular examples on which a uniformly random proper vertex coloring from \(d+2\) colors requires linearly many changes with exponentially high probability. We also determine the distance from every optimal vertex coloring in families of uniquely \(k\)-colorable graphs for each \(k\ge3\).
\end{abstract}

\section{Two ways to schedule the same games}

Represent players by vertices of a graph \(G\) and games by edges. Each round must be a matching, so a \(q\)-round schedule is a proper edge coloring from \([q]=\{1,\ldots,q\}\). A simple graph of maximum degree \(d=\Delta(G)\) is of \emph{Class 2} if its chromatic index \(\chi'(G)\) equals \(d+1\). Graphs are finite and simple unless stated otherwise.

Schauz~\cite{schauz} considered two ways of allowing absences. In the offline model an assignment \(c\) gives each vertex \(v\) a set \(c(v)\) of at most \(t\) positive integers. A game \(uv\) can use round \(i\) precisely when \(i\notin c(u)\cup c(v)\). If \(\chi'_c(G)\) denotes the least \(q\) admitting a proper edge coloring from these allowed rounds in \([q]\), the \emph{\(t\)-avoiding chromatic index} is
\[
                  \Abs(G)=\max_{c:\,|c(v)|\le t\ \forall v}\chi'_c(G).
\]
Absences outside \([q]\) are allowed. In the online model the absent set is revealed at the start of each round and may depend on earlier games. With remaining allowances \(b(v)\), a graph is completable in zero rounds precisely when it has no edges. For \(q>0\), completion means that for every \(U\subseteq\{v:b(v)>0\}\) the organizer can choose a matching \(M\) in \(G-U\) leaving \(G-M\) completable in \(q-1\) rounds with allowances \(b-\mathbf1_U\). The least such \(q\) for \(b\equiv t\) is the \emph{online \(t\)-avoiding chromatic index} \(\On(G)\). In particular, \(\Abs(G)\le\On(G)\).

For each non-edgeless simple graph and positive integer \(t\), Schauz's Conjecture~2.1 predicts \(\Abs(G)=d+2t\). This is always a lower bound. A vertex of degree \(d\) can miss the first \(t\) rounds and all its neighbors the next \(t\), after which its \(d\) games are still to be played. Conjecture~3.2 predicts \(\On(G)=\chi'(G)+2t\) for every non-edgeless multigraph and \(t\ge0\). Again the right side is a lower bound. After \(\chi'(G)-1\) rounds of full attendance some \(uv\) is unplayed. Its two endpoints can now miss successive blocks of \(t\) rounds. Together the predictions suggest a strict gap on simple Class~2 graphs \cite[eq.~(39)]{schauz}. We use the numbering in the arXiv text of~\cite{schauz}.

\paragraph{What was already known.}
Schauz proved both equalities for bipartite multigraphs \cite[Theorems 2.4 and 3.4]{schauz}. For the offline conjecture an obstruction at \(t=1\) predates the scheduling question.
Prescribe one missing round at each vertex, using distinct rounds at adjacent vertices. An edge coloring avoiding these prescriptions is exactly an extension of the vertex coloring to a total coloring.
Hind \cite[Section 3, Fig.~1]{hind} subdivided one edge in each of three copies of \(K_{6,6}\) and identified the subdivision vertices. With one color on each shore, each copy needs an edge of a shore color at the common vertex. Three such edges cannot share two colors. Wong \cite{wong} gave a nonextendible prescription at maximum degree five.

Wu and Peng \cite[Theorem 2.1]{wu} noted the implication for Schauz's conjecture and gave examples for every \(t\) at degree \(2t+2\). They also gave disjoint prescriptions at degree \(4t+2\), with one absence at the common vertex. Both results concern the cost of a particular assignment on blocks joined at one vertex. The offline worst case on those graphs also follows by combining their count with the nearly bipartite list bound of Plantholt and Tipnis \cite[Theorem 8]{plantholt}. The online analogue follows by giving the edges at the common vertex priority and using bipartite edge paintability \cite[Theorem 3.3]{paint}. Here the graph is known throughout. In a round the adversary may withhold games only by declaring players absent.

\paragraph{Where the extra round is lost.}
We first put the obstruction inside a single maximally connected graph. The underlying graph also occurs in the vertex-palette problem of Peng and Wu \cite[Theorem 5]{cores}. At the odd degrees \(2t+1\) and \(4t+1\) the corresponding counts within a block give equality. A block can fit on its own, yet use up all the rounds needed by its neighbors. This yields the two boundary cases of Theorem~\ref{thm:girth}.
Theorem~\ref{thm:repair} quantifies this effect for our disjoint prescriptions. An edge between two centers can meet a demand at both ends, whereas a link to a block helps only one center. Counting the incidences that can be met simultaneously leads to an exact repair formula. We use the resulting examples to study a question of Hind about random vertex colorings in Theorem~\ref{thm:typical}. Finally, we force the optimal vertex partition and show how to attain a matching-capacity bound exactly by splitting the remaining graph into two regular bipartite graphs (Theorem~\ref{thm:sharp}).

\section{A single vertex forces an extra round}\label{sec:dense}

For even \(d\), label the shores of \(K_{d,d}\) by \(A=\{a_0,\ldots,a_{d-1}\}\) and \(B=\{b_0,\ldots,b_{d-1}\}\). Delete \(a_i b_i\) for \(0\le i<d/2\), add one vertex \(z\), and join \(z\) to each endpoint of a deleted edge. Denote the resulting graph by \(G_d\). We call an edge at \(z\) a \emph{spoke} and its other endpoint a \emph{port}.

\begin{theorem}\label{thm:one}
For every \(t\ge1\) and every even \(d>2t\), the graph \(G_d\) is \(d\)-regular, \(d\)-vertex-connected and of Class~2. Its two absence indices satisfy
\[
              \Abs(G_d)=\On(G_d)=d+2t+1=\chi'(G_d)+2t .
\]
If \(d>4t\), the same offline value is attained by \(t\)-element absence sets disjoint at adjacent vertices.
\end{theorem}

The lower bound can be read directly from the nine-vertex graph in Figure~\ref{fig:four}. Let \(A\) and \(z\) miss round~1 and let \(B\) miss round~2. Nobody can play in round~1, and every game available in round~2 meets \(z\). A matching on nine vertices contains at most four games. Six rounds therefore accommodate at most \(0+1+4\cdot4=17\) of the 18 games.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.48\linewidth}\centering
{\small\bfseries The games and absences}\par\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  ball/.style={circle,fill=black,inner sep=0pt,minimum size=4pt}]
  \foreach \i in {0,...,3}{
    \coordinate (a\i) at (0,-.55*\i);
    \coordinate (b\i) at (3.0,-.55*\i);
  }
  \coordinate (z) at (1.5,.9);
  \foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
    \ifnum\i=\j\relax
      \ifnum\i<2 \draw[ordinary,dashed] (a\i)--(b\j);
      \else \draw[ordinary!72,line width=.5pt] (a\i)--(b\j);\fi
    \else \draw[ordinary!72,line width=.5pt] (a\i)--(b\j);\fi
  }}
  \draw[inkblue,line width=1.35pt] (a0)--(b1);
  \foreach \v in {a0,b0}{\draw[spoke,line width=1pt] (z)--(\v);}
  \draw[spoke,line width=1pt] (z) .. controls (.55,1.02) and (-.40,.60) .. (-.38,.02) .. controls (-.39,-.22) and (-.20,-.48) .. (a1);
  \draw[spoke,line width=1pt] (z) .. controls (2.45,1.02) and (3.40,.60) .. (3.38,.02) .. controls (3.39,-.22) and (3.20,-.48) .. (b1);
  \foreach \i in {0,...,3}{
    \node[ball] at (a\i) {};
    \node[anchor=east] at (-.45,-.55*\i) {$a_{\i}$};
    \node[ball] at (b\i) {};
    \node[anchor=west] at (3.45,-.55*\i) {$b_{\i}$};
  }
  \node[ball,fill=spoke,label=above:{$z\ \{1\}$}] at (z) {};
  \node[below] at (0,-1.80) {$A\ \{1\}$};
  \node[below] at (3,-1.80) {$B\ \{2\}$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.50\linewidth}\centering
{\small\bfseries Outgoing arcs at \(a_0b_1\)}\par\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,
  game/.style={draw=ordinary,rounded corners=2pt,inner xsep=5pt,inner ysep=2pt}]
  \node[game,draw=inkblue,thick] (source) at (0,.05) {$a_0b_1\ (1)$};
  \node[game,draw=spoke] (s1) at (3.0,1.12) {$za_0$};
  \node[game,draw=spoke] (s2) at (3.0,.40) {$zb_1$};
  \node[game] (r2) at (3.0,-.32) {$a_3b_1\ (2)$};
  \node[game] (r3) at (3.0,-1.04) {$a_2b_1\ (3)$};
  \foreach \v in {s1,s2,r2,r3}{\draw[->,inkblue] (source.east)--(\v.west);}
  \node[font=\footnotesize,align=center] at (1.4,-1.75)
     {Parentheses give the residue\\of an ordinary game.};
\end{tikzpicture}
\end{minipage}
\caption{The graph \(G_4\). Dashed segments mark the two deleted diagonals. Braces give the absent round. The highlighted edge has residue \(1\). At \(a_0\) the missing diagonal removes its only smaller residue. At \(b_1\) residues 2 and 3 are preferred. Both spokes have priority, giving the four arcs at right.}\label{fig:four}
\end{figure}

\Needspace{6\baselineskip}
Let \(H\) be \(d\)-regular and bipartite, with shores \(A,B\) of size \(N\) each. Replace \(m\) independent edges by pairs of spokes at a single new vertex \(z\). Write \(L\) for the result. It has \(2N+1\) vertices and \(dN+m\) edges. Choose disjoint \(t\)-subsets \(I,J\) of the first \(d+2t\) rounds. Give \(I\) to \(A\cup\{z\}\) and \(J\) to \(B\). Rounds in \(I\) are empty. In a round of \(J\) every eligible game meets \(z\). Odd order bounds each remaining matching by \(N\), giving a total of at most \(dN+t\) games.

For a proper assignment, meaning that adjacent vertices have disjoint absence sets, suppose \(d\ge t\) and give \(A,B,z\) three pairwise disjoint \(t\)-sets \(I,J,K\), respectively. In each round of \(I\cup J\) all eligible games now meet \(z\). Consequently the two upper bounds on the number of games played in \(d+2t\) rounds are
\begin{equation}\label{eq:capacity}
     dN+t \quad\text{for the first assignment},\qquad
     dN+2t \quad\text{for the proper assignment}.
\end{equation}
For \(G_d\) we have \(N=d\) and \(m=d/2\). The deficits are positive for \(d>2t\) and \(d>4t\), respectively. For \(t=1\) the first even degrees satisfying the two strict inequalities are 4 and 6. In the proper example eight rounds have capacity \(1+1+6\cdot6=38\) on a graph with 13 vertices and 39 edges.

\paragraph{Connectivity.}
Every vertex of \(G_d\) has degree \(d\). Delete at most \(d-1\) vertices. Both shores survive, with at least \(d+1\) original vertices between them. If both shores retain at least two vertices, one has at least three since \(d\ge4\). Any two vertices of the smaller shore have a common neighbor on the larger, as each lacks at most one cross neighbor. Every vertex on the larger shore sees the smaller one. If just one vertex \(a\) survives on a shore, all deletions were on that shore. Its only possible nonneighbor on the other shore is its former diagonal partner, connected to \(a\) through \(z\). In all cases a surviving \(z\) retains a neighbor. This proves \(d\)-connectivity, and deleting all neighbors of any vertex gives a cut of size \(d\).

\paragraph{Why one more round suffices.}
Suppose \(F\) has maximum degree \(d\) and \(F-z\) is bipartite.
In \(d+2t+1\) rounds each edge is available at least \(d+1\) times if still unplayed. Give absolute priority to games at \(z\), playing one whenever possible. Each such game can be passed over in favor of at most \(d-1\) others.
For an edge \(uv\) of \(F-z\), write \(s_x=\mathbf 1_{\{xz\in E(F)\}}\).
Even after suppressing offers blocked by the priority games, a still unplayed edge receives at least the following number of offers.
\[
 d+1-s_u-s_v\ \ge\ \max\{d_{F-z}(u),d_{F-z}(v)\}.
\]
By bipartite edge paintability \cite[Theorem 3.3]{paint}, a matching can be selected from each successive offer set so that every edge is played by its indicated quota on the right. For announced absences the same argument uses the local list theorem \cite[Theorem 3]{bkw}, as noted after Theorem~12 of~\cite{plantholt}. The next section gives a self-contained orientation for our graphs, including a bound on the spokes that will allow further games at \(z\).

\section{An online strategy from the line graph}\label{sec:kernels}

Charge each postponement to a game played in the same round. To specify which games can receive the charge, orient the \emph{line graph}, whose vertices are games and whose edges join games sharing a player. A \emph{kernel} of a digraph is an independent set \(K\) such that each vertex outside \(K\) has an arc into \(K\). An orientation is \emph{kernel-perfect} if every induced subdigraph has a kernel, including the empty subdigraph.

\begin{lemma}\label{lem:rounds}
If the line graph of \(F\) has a kernel-perfect orientation of maximum outdegree \(D\), then \(\chi^t_{\OL}(F)\le D+2t+1\) for every \(t\ge0\).
\end{lemma}
\begin{proof}
Offer exactly the unplayed games whose players are present, and play a kernel of those offers. Each time a game is offered and postponed, one of its out-neighbors is played and removed permanently. This happens at most \(D\) times to that game. Its two players can withhold it in at most \(2t\) rounds in total. Hence it is played by round \(D+2t+1\).
\end{proof}

We shall use the following form of the stable matching argument of Gale and Shapley~\cite{gs}, as in Galvin's bipartite line-graph orientation~\cite{galvin}. Give each vertex of a bipartite graph a strict order on its incident edges. Direct each line-graph adjacency toward the preferred edge at the common endpoint. In any set of offered edges, let unmatched vertices of the left shore propose along their remaining offers, from best to worst. A right vertex holds its favorite proposal so far, releasing the previous one if necessary. Each edge receives at most one proposal. At termination the held proposals are a matching. For an unchosen offered edge \(uv\), either \(u\) holds a better match, or \(u\) proposed to \(v\) and \(v\) holds a better match. Thus every such edge points into the matching. This proves kernel-perfection for the bipartite orientation with arbitrary strict preferences.

\begin{lemma}\label{lem:apex}
Let \(H\) be a simple \(d\)-regular bipartite graph whose edges are partitioned into perfect matchings \(P_0,\ldots,P_{d-1}\). Replace \(m\) edges of \(P_0\) by pairs of spokes at one new vertex \(z\), where \(1\le 2m\le d\). The line graph of the resulting graph \(L\) has a kernel-perfect orientation of maximum outdegree at most \(d\). Each spoke has outdegree at most \(2m-1\).
\end{lemma}
\begin{proof}
Call \(i\) the residue of an ordinary edge belonging to \(P_i\). The \(A\)-shore prefers smaller residues and the \(B\)-shore prefers larger ones. Each port prefers its spoke to every ordinary edge. Order the spokes strictly at \(z\), and again direct arcs toward preferred edges.

An ordinary edge of residue \(i\) has at most \(i+(d-1-i)=d-1\) preferred ordinary neighbors. This leaves room for one preferred spoke. If both endpoints are ports, the edge has nonzero residue and the missing edge of \(P_0\) at its \(A\)-end removes one of the \(i\) smaller residues. There is then room for both spokes. A spoke points only to higher-ranked spokes at \(z\).

In any set of offers containing spokes, choose the highest-ranked offered spoke, and discard it and its neighbors from the remaining offers. Every discarded neighbor points to that spoke, by the order at \(z\) or by the port's preference. If no spoke was offered, skip this step. The remaining graph of offers is bipartite. Its stable matching, together with the chosen spoke when present, is independent and absorbs all other offers.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:one}]
In \(K_{d,d}\) assign \(a_i b_j\) residue \(j-i\bmod d\), using representatives \(0,\ldots,d-1\). These residue classes are perfect matchings, and the deleted edges have residue zero. Lemmas~\ref{lem:rounds} and~\ref{lem:apex} give the online upper bound. With \(t=0\) they supply a \((d+1)\)-edge coloring. Since \(G_d\) has \(d^2+d/2\) edges while \(d\) matchings cover at most \(d^2\), it is of Class~2. The inequalities in~\eqref{eq:capacity} give the asserted equalities. In particular the same known schedule of absences suffices to force the worst-case online time.
\end{proof}

The orientation also works at \(d=2\). Together with Schauz's online lower bound it gives \(\chi^t_{\OL}(G_d)=d+2t+1\) for every even \(d\ge2\) and every \(t\ge0\), without the inequality \(d>2t\) used for the offline obstruction.

\section{Regular examples of arbitrary girth}\label{sec:girth}

\begin{theorem}\label{thm:girth}
For integers \(t\ge1\), \(d\ge2t+1\) and \(g\ge3\), there is a connected, simple, 3-chromatic \(d\)-regular Class~2 graph \(G\) of girth at least \(g\) with
\[
                  \Abs(G)=\On(G)=d+2t+1.
\]
For \(d\ge4t+1\) the offline value is attained by \(t\)-element sets disjoint at adjacent vertices.
\end{theorem}

The matching count in~\eqref{eq:capacity} only uses the number of deleted edges. We can take them in separate graphs, making the cycles as long as we wish. We include a construction of the bipartite input to keep the argument self-contained.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:algebra}
For \(d\ge2\) and \(g\ge3\) there is a finite connected simple \(d\)-regular bipartite graph of girth at least \(g\), equipped with a partition into \(d\) perfect matchings.
\end{lemma}
\begin{proof}
Choose a prime \(p\ge g\). In the associative algebra of noncommuting polynomials in \(X_1,\ldots,X_d\) over \(\F_p\), set all words of length at least \(p\) to zero. The quotient has a basis consisting of the words of length less than \(p\), including the empty word. The ideal \(I\) spanned by the nonempty words satisfies \(I^p=0\), so \(1+I\) is a finite group under multiplication. Indeed a finite geometric series inverts \(1+x\) for \(x\in I\). Put \(s_i=1+X_i\).

No nonempty freely reduced word of length less than \(p\) in the letters \(s_i^{\pm1}\) evaluates to the identity. To see this, group consecutive powers of the same generator as \(s_{i_1}^{e_1}\cdots s_{i_\ell}^{e_\ell}\). Consecutive indices differ and \(0<|e_j|<p\). In the expansion, the coefficient of \(X_{i_1}\cdots X_{i_\ell}\) is \(\prod_{j=1}^\ell e_j\). Indeed the target monomial has \(\ell\) runs of equal letters, and each syllable can supply at most one run. Every syllable must therefore contribute exactly its linear term, whose coefficient is \(e_j\) also for a negative exponent. This monomial survives truncation and its coefficient is nonzero.

For an explicit connected component, let \(K=\langle s_i s_j^{-1}:1\le i,j\le d\rangle\). Use a left copy of \(K\) and a right copy of the coset \(Ks_1\), joining \(u\) to \(us_i\) for every \(i\). The equality \(Ks_i=Ks_1\) makes multiplication by \(s_i\) a bijection between shores, so each direction is a perfect matching. Their edges are distinct since the \(s_i\) have different linear terms. Two steps on the left implement any generator \(s_i s_j^{-1}\) of \(K\), hence reach the entire left shore from \(1\), and one further step reaches every right vertex. A simple cycle yields a word alternating between generators and their inverses. It is freely reduced since consecutive traversals of the same direction in opposite senses would retrace an edge. It represents the identity, so has length at least~\(p\).
\end{proof}

\Needspace{10\baselineskip}
\paragraph{A lobe.}
Take \(m\ge1\) disjoint connected \(d\)-regular bipartite graphs with labeled perfect matchings, each of girth at least \(g\). In piece \(j\) delete an edge \(a_jb_j\) of its first matching, with \(a_j\) on the left. Add the \(2m\) spokes from a common apex \(z\) to the exposed ends. This is a \emph{lobe}. If its left shores have \(N\) vertices in total, it has \(2N+1\) vertices and \(dN+m\) edges.

The deleted edge lies on an even cycle in the union of its matching with any other factor. Deleting it preserves connectivity, and its two-edge replacement gives an odd cycle. A simple cycle through \(z\) in the lobe uses the two spokes of one piece and is one edge longer than a cycle there. The lobe is therefore 3-chromatic and has girth at least \(g\). It needs more than \(d\) matchings.

\paragraph{Joining lobes.}
Let \(S\) be a connected bipartite graph with vertex set \(Y\cup Z\), where \(Z\) is a nonempty independent set and \(Y\) is its complement. We call \(S\) the \emph{connecting graph} and the vertices of \(Y\) the \emph{centers}. Assume
\begin{equation}\label{eq:degrees}
 d_S(y)=d\quad(y\in Y),\qquad d_S(z)=d-2m_z\quad(z\in Z),\qquad m_z\ge1.
\end{equation}
At each \(z\) attach a lobe with \(m_z\) pieces by identifying its apex with \(z\). Write \(G\) for the assembled graph. Color \(Y\) by \(0,1\) according to the bipartition of \(S\), every \(z\) by 2, and each pair of shores by \(0,1\). This is a proper three-coloring. The graph is connected and \(d\)-regular, and every cycle lies in \(S\) or in one lobe.

\begin{proposition}\label{prop:join}
Every such \(G\) is of Class~2 and satisfies \(\chi^t_{\OL}(G)=d+2t+1\) for every \(t\ge0\).
\end{proposition}
\begin{proof}
Color the edges of \(S\) with residues \(0,\ldots,d-1\), preferring smaller and larger residues on its two shores. For completeness, in any bipartite graph of maximum degree at most \(b>0\) we may pad the shores to equal size and add edges, allowing repetitions, between vertices of positive degree deficit until all degrees are \(b\). The deficits on the two sides sum to the same number. Counting edges out of a subset of one shore gives Hall's condition. Removing perfect matchings successively gives the required \(b\) colors on restriction.

Use Lemma~\ref{lem:apex} within each lobe. Give the edges of \(S\) priority over every incident spoke. A spoke at \(z\) has outdegree at most \(2m_z-1+d_S(z)=d-1\). Edges in \(S\) have outdegree at most \(d-1\), and other edges at most \(d\).
For any offers take a stable matching of those in \(S\), discard lobe offers meeting it and take a kernel of each remaining set of lobe offers. Every discarded edge points to the matching, so the union is a kernel. Lemma~\ref{lem:rounds} gives the upper bound. At \(t=0\) it gives a \((d+1)\)-edge coloring, and one lobe rules out \(d\) colors. Schauz's adaptive lower bound now applies.
\end{proof}

For even \(d\) we may take just one apex and no centers. For odd \(d\) we often take a path on \(h\ge1\) centers and add \(d-d_{S[Y]}(y)\) private leaves at each \(y\), using the leaves as \(Z\) (Figure~\ref{fig:tree}). Every lobe then has \(m=\lfloor d/2\rfloor\) pieces and the path construction has
\begin{equation}\label{eq:number}
                |Z|=dh-2(h-1)=(d-2)h+2 .
\end{equation}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.47\linewidth}\centering
{\small\bfseries The connecting tree}\par\smallskip
\begin{tikzpicture}[x=.94cm,y=.94cm,font=\small,
  ctr/.style={circle,draw=inkblue,fill=white,minimum size=16pt,inner sep=1pt},
  leaf/.style={circle,fill=spoke,minimum size=4pt,inner sep=0pt}]
  \coordinate (c0) at (0,0); \coordinate (c1) at (2.2,0);
  \draw[inkblue,thick] (c0)--(c1);
  \foreach \a in {88,123,158,202,237,272}{
    \path (c0) ++(\a:1.32) coordinate (l);
    \draw[ordinary] (c0)--(l); \node[leaf] at (l) {};
    \path (c1) ++({180-\a}:1.32) coordinate (r);
    \draw[ordinary] (c1)--(r); \node[leaf] at (r) {};
  }
  \node[ctr] at (c0) {$0$}; \node[ctr] at (c1) {$1$};
  \node[font=\footnotesize] at (1.1,-1.88) {Each dot is a lobe apex.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.51\linewidth}\centering
{\small\bfseries One lobe at a leaf}\par\smallskip
\begin{tikzpicture}[x=.94cm,y=.94cm,font=\small,
  port/.style={circle,fill=black,minimum size=3pt,inner sep=0pt}]
  \coordinate (ap) at (1.3,0);
  \draw[ordinary,thick] (-.10,0)--(ap) node[midway,above,font=\footnotesize]{bridge};
  \foreach \j/\y in {1/1.12,2/0,3/-1.12}{
    \draw[draw=ordinary,fill=ordinary!5,rounded corners=2pt]
        (2.80,\y-.36) rectangle (5.42,\y+.36);
    \node at (4.12,\y) {$H_{\j}-a_{\j}b_{\j}$};
    \foreach \offset in {-.19,.19}{
      \draw[spoke,line width=.8pt] (ap)--(2.80,\y+\offset);
      \node[port] at (2.80,\y+\offset) {};
    }
  }
  \node[circle,fill=spoke,minimum size=5pt,inner sep=0pt,label=below:{$z$}] at (ap) {};
  \node[font=\footnotesize] at (2.7,-1.88) {Each piece contributes two ports.};
\end{tikzpicture}
\end{minipage}
\caption{The odd-degree construction for \(d=7\) and \(h=2\). Each center has six lobe bridges and one path edge. Expanding a leaf exposes six spokes and three bipartite pieces. In this example each lobe forces exactly one change to the prescribed vertex colors.}\label{fig:tree}
\end{figure}

\FloatBarrier
\begin{proof}[Proof of Theorem~\ref{thm:girth}]
Use one lobe for even \(d\) and a single center with \(d\) leaf lobes for odd \(d\). Put \(m=\lfloor d/2\rfloor\).
Proposition~\ref{prop:join} settles the online value. For a contradiction suppose that there is an offline schedule in \(q=d+2t\) rounds. Partition these rounds into \(I,J,K,D\) of sizes \(t,t,t,d-t\), respectively. The two shores in every piece miss \(I,J\), respectively. Hence every piece needs a spoke in \(I\cup J\), since \(d\) other matchings cover at most \(dN_j\) of its \(dN_j+1\) games, counting its two spokes and writing \(N_j\) for the size of one shore.

First let all apices miss \(I\) and the center, if present, miss \(K\). We have \(m\ge t\), and only \(J\) can meet these \(m\) demands at each apex. If \(m>t\) this is impossible. Otherwise \(d=2t+1\). Each apex must spend all of \(J\) on spokes, so its edge to the center must use \(D\). There are \(d\) such edges and only \(d-t\) rounds in \(D\).

For disjoint absences let all apices miss \(K\) and the center, if present, miss \(I\). Now \(m\ge2t\), with an immediate contradiction if \(m>2t\). At \(d=4t+1\) the spokes exhaust \(I\cup J\) at each apex. Once again all \(d\) edges of the center would have to use \(D\).
\end{proof}

At either boundary an isolated lobe does fit. Use a different available round in \(I\cup J\) on one spoke per piece, choosing its end on the opposite shore. On the other spoke use a distinct ordinary round from \([q]\setminus(I\cup J)\) available at \(z\). There are at least \(m\) such rounds. Give it to the factor containing the deleted edge as well, and biject the remaining ordinary rounds with the intact factors. The obstruction arises when the center is joined to the lobes. For \(t=1\) the disjoint case uses the same two-block argument as~\cite[Theorem 3.1]{protected}. There the width-five example has labels only at vertices of degree four. Here all vertices have degree five and carry prescriptions.

For \(t=1\) the unrestricted construction starts at the least possible maximum degree, namely three. In fact if \(d=2\) and \(t\ge1\), every edge has at least two allowed rounds in \([2+2t]\). Paths can be colored greedily. On a cycle with unequal lists on consecutive edges, start with a color on one of them absent from the other and go around to the other edge last. Identical lists suffice unless we have an odd cycle and a common two-element list. In that case each adjacent pair of absence sets partitions the same \(2t\)-set into two \(t\)-sets. They would alternate around an odd cycle. For \(d=1\) the graph is a matching apart from isolated vertices.

\paragraph{Using one connected bipartite input.}
When a bound in~\eqref{eq:capacity} falls short of the edge count, we may choose all \(m\) deleted edges in one connected graph \(H\). Lemma~\ref{lem:algebra} provides inputs of unbounded order at fixed \(d\), since a finite graph of minimum degree two contains a cycle and its girth can be made arbitrarily large. Take girth at least \(g\) and a factor with more than \(2m\sum_{i=0}^{g}d^i\) edges. Greedily choose \(m\) edges of this factor whose endpoint pairs are at mutual distance at least \(g\). Each choice forbids at most \(2\sum_{i=0}^{g}d^i\) candidates, by counting vertices near its two ends. Replace the chosen edges by pairs of spokes through \(z\). Their replacement paths preserve connectivity. A cycle through \(z\) either connects ports from different pairs, at distance at least \(g\) in \(H\), or uses an alternative path for one deleted edge, of length at least \(g-1\). The count in~\eqref{eq:capacity} and Lemma~\ref{lem:apex} apply directly. We use separate pieces below to be able to permute their factor colors independently.

\section{Distance from a prescribed vertex coloring}\label{sec:distance}

A total coloring separates adjacent vertices, incident edges and each edge from both its endpoints. The Total Coloring Conjecture \cite[Conjecture 1.1]{hind} asks for the existence of a total coloring with at most \(d+2\) colors. An obstruction to extending a fixed vertex coloring leaves the choice of a different coloring open. We ask how many vertices have to change, allowing the edges to be colored afresh.

Use a common palette \(P\) of \(d+2\) names containing the prescribed vertex colors. For a proper vertex coloring \(f_0\), write
\[
 \delta_{d+2}(G,f_0)=
 \min_{\Phi}\big|\{v\in V(G):\Phi(v)\ne f_0(v)\}\big|,
\]
where \(\Phi\) ranges over total colorings from \(P\), with minimum \(+\infty\) if there are none. All permutations of the palette are available in this minimum. An \emph{optimal vertex coloring} uses exactly \(\chi(G)\) colors. A graph is \emph{uniquely \(k\)-colorable} if its chromatic number is \(k\) and its partition into \(k\) color classes is unique up to renaming.

\Needspace{17\baselineskip}
\begin{theorem}\label{thm:pins}
The following hold for the \((d+2)\)-color palette.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every even \(d\ge4\) and \(g\ge3\), there is a connected odd-order \(d\)-regular 3-chromatic Class~2 graph of girth at least \(g\) with a proper three-coloring \(f_0\) such that \(\delta_{d+2}(G,f_0)=d/2-2\).
\item For every odd \(d=2m+1\ge7\), \(g\ge3\), and even \(h\ge2\), there is a connected \(d\)-regular 3-chromatic Class~2 graph of girth at least \(g\) with a proper three-coloring \(f_0\) such that
\[
              \delta_{d+2}(G,f_0)=(m-2)\big((d-2)h+2\big).
\]
\item For every \(k\ge3\) and arbitrarily large \(d\) there are connected uniquely \(k\)-colorable Class~2 graphs of maximum degree \(d\) on which any \((d+2)\)-total coloring requires more than \(k\) vertex colors and differs from every optimal vertex coloring in at least \(d/2-O(k)\) positions. For \(k=3\) and every even \(d\ge12\) there is a regular family with minimum total palette exactly \(d+3\) under a three-vertex-color restriction.
\end{enumerate}
\end{theorem}

For the constructions in part~(c), Theorem~\ref{thm:sharp} below gives exact finite distances throughout the regular family and for all sufficiently large degrees in the grouped family. We first record the counting principle behind the lower bounds.

\begin{lemma}\label{lem:edits}
Let \(F\) be a subgraph of \(G\) and let the palette \(P\) contain the names of \(f_0\). For each \(c\in P\) let \(M_c\) be an upper bound on the matching number of \(F-f_0^{-1}(c)\). Every total coloring from \(P\) changes at least \(|E(F)|-\sum_{c\in P} M_c\) vertex colors in \(F\).
\end{lemma}
\begin{proof}
In the proposed coloring, at most \(M_c\) edges of color \(c\) in \(F\) avoid all vertices originally colored \(c\). Each remaining edge of that color has an endpoint that left \(c\). Charge one such endpoint. Edges of color \(c\) form a matching, and each charged vertex has just one original color. Hence all charges are to distinct changed vertices.
\end{proof}

\subsection{Changing individual absences}\label{sec:match}
We now allow \(1\le t\le d\) and work on a graph assembled as in~\eqref{eq:degrees}.
Partition the \(q=d+2t\) rounds into \(I,J,K,D\) as in the proof of Theorem~\ref{thm:girth}. Call \(I\cup J\cup K\) the \emph{special} rounds. The prescription \(c_0\) gives \(I,J,K\), respectively, to the vertices colored \(0,1,2\) in our three-coloring. A repair replaces these sets by \(t\)-subsets \(c(v)\) of \([q]\), disjoint at adjacent vertices, that admit a schedule in \([q]\). Its cost is
\[
                 \sum_{v\in V(G)} |c_0(v)\setminus c(v)|.
\]
Denote the minimum by \(\rho_t\). In particular, \(\rho_1=\delta_{d+2}(G,f_0)\) after identifying the singleton sets \(I,J,K\) with the three vertex colors of \(f_0\).

Every center needs at least \(t\) special games, since there are only \(d-t\) other rounds. At an apex the pieces compete for the same special rounds as the links to centers. Each piece needs one round in \(I\cup J\) unless a shore prescription changes. The following optimization counts how many center demands can be met without taking a round away from a piece.

Put \(R=S[Y]\), call the \(Y,Z\) edges of \(S\) \emph{links}, and write \(x_+=\max\{x,0\}\).
Set
\[
       b_y=t\quad (y\in Y),\qquad b_z=\min\{t,(2t-m_z)_+\}\quad(z\in Z).
\]
A \(b\)-matching is a set of edges meeting each vertex \(v\) at most \(b_v\) times. Its weight is the number of incidences with \(Y\), so an edge in \(R\) has weight two and a link has weight one. Let \(W\) be the maximum such weight in \(S\).

\begin{theorem}[Exact repair cost]\label{thm:repair}
For the prescription \(c_0\),
\begin{equation}\label{eq:repair}
       \rho_t=\sum_{z\in Z}(m_z-2t)_+ + t|Y|-W .
\end{equation}
There is an optimal repair that moves one absence at each of some left ports and makes no other changes. Even allowing arbitrary deletions of individual absences without replacements cannot lower the cost.
\end{theorem}

\begin{proof}
\emph{Lower bound.}
Charge a use of an originally forbidden round at a vertex to the deletion of that absence. No two games can use the same charge.
In any repaired schedule mark, at each \(y\), exactly \(t\) incidences of special edges. Include all incidences there of edges of \(R\) played in \(K\), of which there are at most \(t\).
Keep edges of \(R\) marked at both ends. An edge of \(R\) marked at only one end must use \(I\) or \(J\), so it costs a deletion at its endpoint originally missing that round, whichever end marked it.

Write \(k_z\) for the number of links marked at \(Y\) and ending at \(z\). Keep as many as possible up to \(b_z\) of these at each \(z\), discarding just \((k_z-b_z)_+\) marks. We claim that the cost at the lobe and its links is at least
\begin{equation}\label{eq:local}
             (m_z-2t)_++(k_z-b_z)_+ .
\end{equation}
Indeed, for each piece either charge a deletion on a shore or select a spoke played in \(I\cup J\), as in the proof of Theorem~\ref{thm:girth}. These selected spokes and the marked links use distinct special rounds at \(z\). At most \(2t\) use \(I\cup J\), and each use of \(K\) costs a deletion at \(z\). This gives at least \((m_z+k_z-2t)_+\) deletions, precisely~\eqref{eq:local} when \(m_z\ge t\).
If \(m_z<t\) and there is a marked link, all centers incident with \(z\) lie on the same side of \(S\) and have the same prescription. Only \(t\) special rounds were allowed on their links. Thus at least \((k_z-t)_+\) of the links cost a deletion at one endpoint, giving~\eqref{eq:local} in this case too. For \(m_z<t\) and \(k_z=0\) the bound is zero.

The charges are disjoint, including charges at centers, where distinct incident games have different rounds. The kept edges form a \(b\)-matching. At least \(t|Y|-W\) marks were lost, proving the lower bound even for deletions.

\medskip
\noindent\emph{Choosing the special games in \(S\).}
We need a little more than a maximum-weight \(b\)-matching. Each center must be covered \(t\) times, and the edges left for \(D\) must have maximum degree at most \(d-t\). We give the details because filling unused places independently at the centers need not respect the quotas at the apices.

Begin with an optimum \(b\)-matching \(M\) and set \(T=M\). Temporarily allow degree \(t\) everywhere. For any such set \(T\) write
\[
              w(T)=\sum_{y\in Y}d_T(y)-\sum_{z\in Z}(d_T(z)-b_z)_+ .
\]
Trimming excess links shows \(w(T)\le W=w(M)\).
As a comparison set take the union \(P\) of \(t\) color classes of a \(d\)-edge coloring of \(S\). It has degree \(t\) at every center.
In \(P\triangle T\) pair edges of \(P\setminus T\) with edges of \(T\setminus P\) at each vertex as far as possible. These pairs decompose the difference into alternating trails and circuits. A center short of \(t\) starts a trail with an unpaired edge of \(P\). Switch membership along that trail. The other end either gains an edge where \(P\) has larger degree, or loses one where \(T\) has larger degree. A loss can occur only at an apex. The start gains one, and a gain at an apex increases its penalty by at most one. All changes are toward the comparison degrees. Thus the switch respects the relaxed capacities and cannot decrease \(w\). Repeat, comparing the current set with \(P\) each time. The total shortfall at the centers strictly decreases.

We now have \(w(T)=W\) and \(d_T(y)=t\) for all \(y\).
From now on write \(k_z=d_T(z)\) at an apex. To leave at most \(d-t\) edges for \(D\) we need \(k_z\ge t-2m_z\). If this fails, \(m_z<t\) and \(b_z=t\).
Compare just the links of \(T\) and \(P\) by the same pairing procedure, starting at such a deficient \(z\). The comparison has at least \(t-2m_z\) links there since \(S-P\) has maximum degree at most \(d-t\).
By parity in the link graph the other end either gains a link at a center or loses one at an apex. In the first case the new link count is at most the center's link count in \(P\), hence at most \(t\). In the second the new count at the losing apex \(v\) is at least \(d_P(v)\ge t-2m_v\). Thus these switches eliminate the shortfalls and keep \(\sum_z(k_z-b_z)_+\le t|Y|-W\), since a deficient apex incurs no penalty and a loss at the other end cannot increase it.
A center may now have more than \(t\) special edges, but at most \(t\) of each kind, links and edges of \(R\).

Give \(T\cap E(R)\) colors from \(K\). Color the links in \(T\) from \(J\) if their center misses \(I\), and from \(I\) if it misses \(J\). Each of these three bipartite graphs has maximum degree at most \(t\), so the indicated edge colorings exist. Color \(S-T\) from \(D\) by the same argument. If \(t=d\), this last graph is edgeless.

\medskip
\noindent\emph{Filling a lobe.}
There are \(2t-k_z\) unused rounds of \(I\cup J\) at \(z\).
A spoke to the left may take a round of \(J\), and one to the right a round of \(I\).
Use as many of each kind as possible, on different pieces first. More explicitly, if \(u\) and \(v\) rounds of the two kinds remain, put \(\min\{u,m_z\}\) on the first pieces and \(\min\{v,m_z\}\) on the last pieces, on opposite spokes. This leaves exactly
\[
                         (m_z+k_z-2t)_+
\]
pieces with neither spoke special.
There are enough unused colors of \(D\) for all uncolored spokes. Indeed \(2m_z-t+k_z\) are available, so we need at least \(t-k_z\) special spokes. Each kind has at least \(t-k_z\) available rounds and \(2m_z\ge t-k_z\). Thus \(\min\{u,m_z\}+\min\{v,m_z\}\ge 2\min\{t-k_z,m_z\}\ge t-k_z\). Assign different available colors of \(D\) to the remaining spokes.

Within a piece the factor that lost \(ab\) misses just the left port \(a\) and the right port \(b\). Assign the \(d\) colors of \(K\cup D\) bijectively to the factors. If both spokes are special any bijection works. If just one is special, assign the other spoke's color to the broken factor.

\Needspace{10\baselineskip}
If neither is special, let \(za,zb\) have colors \(r,p\in D\), respectively. Assign \(p\) to the broken factor and \(r\) to an intact factor. Change the color of its edge \(aw\) to any \(i\in I\), and replace \(i\) by \(p\) in the prescription at \(a\). Color \(p\) is missing there, the change frees \(r\) for \(za\), and \(w\ne b\) on the right sees no other edge of color \(i\). All neighbors of \(a\) have prescription \(J\) or \(K\). Distinct pieces change different ports, and only the already assigned spokes meet at the apex. This completes the schedule with cost at most
\[
 \sum_z (m_z+k_z-2t)_+
 \ \le\ \sum_z (m_z-2t)_+ + \sum_z(k_z-b_z)_+
 \ \le\ \sum_z (m_z-2t)_+ + t|Y|-W .
\]
\end{proof}

\begin{corollary}\label{cor:transition}
If \(d\le4t\), every prescription \(c_0\) in Theorem~\ref{thm:repair} fits in \(d+2t\) rounds without changes. For each \(d>4t\) some such prescription fails, even at arbitrarily large girth.
\end{corollary}
\begin{proof}
Put weight \(t/d\) on every edge of \(S\). This meets each center quota exactly. At an apex,
\[
          \frac{t}{d}(d-2m_z)\le 2t-m_z
          \quad\Longleftrightarrow\quad m_z(d-2t)\le dt ,
\]
which holds for \(2m_z\le d\le4t\). The weight there is also at most \(t\).
To round the fractional edges, alternately increase and decrease weights around an even cycle until an edge becomes integral. If no cycle remains, do the same along a path between leaves of the fractional forest. A leaf has nonintegral sum, so changing its sole fractional edge within \([0,1]\) preserves its integer bounds and it cannot be a center. Each step removes at least one fractional edge, giving \(W=t|Y|\). Also \(m_z\le2t\), so~\eqref{eq:repair} gives zero. The other direction is the proper construction in Theorem~\ref{thm:girth}.
\end{proof}

This threshold concerns the stated prescriptions. It makes no assertion about arbitrary proper absence sets in the smaller degrees.

\section{Exact distances and typical prescriptions}\label{sec:typical}

If \(t=1\) and every \(m_z\ge2\), no link has positive capacity at its apex. Writing \(\nu\) for matching number, Theorem~\ref{thm:repair} reduces to
\begin{equation}\label{eq:one}
           \delta_{d+2}(G,f_0)=\sum_{z\in Z}(m_z-2)+|Y|-2\nu(S[Y]).
\end{equation}
The term \(|Y|-2\nu(S[Y])\) counts the centers missed by a maximum matching. At \(d=5\) a single center with five leaf lobes needs one change, even though each lobe extends on its own. Two adjacent centers with four leaf lobes each need no changes at all. Their common edge can use color 2, meeting both demands.

\begin{proof}[Proof of Theorem~\ref{thm:pins}\textup{(a),(b)}]
For even \(d\) use one lobe of odd order with \(m=d/2\) and \(Y=\varnothing\). For odd \(d=2m+1\) use the path construction of~\eqref{eq:number}. A path on \(h\) vertices leaves \(h\bmod 2\) vertices unmatched by a maximum matching. Thus for all odd \(d\ge5\) and all \(h\ge1\) the distance is
\[
               (m-2)\big((d-2)h+2\big)+(h\bmod 2).
\]
This gives the asserted values and also explains the one extra change for an odd path. The graph properties follow from Section~\ref{sec:girth}.
\end{proof}

\paragraph{A question of Hind.}
After giving a nonextendible prescription, Hind \cite[Section 3, Statement B]{hind} suggested that most proper vertex colorings might extend, leaving the meaning of \emph{most} unspecified. We use the uniform distribution on proper maps to a fixed labeled palette, with no requirement that every color occur. The graphs below do have total colorings in this palette.

\begin{theorem}\label{thm:typical}
Fix \(d\ge5\) and \(g\ge3\). There are constants \(\alpha,\beta>0\) and arbitrarily large connected \(d\)-regular, 3-chromatic Class~2 graphs \(G\) of girth at least \(g\) with the following properties. An explicit optimal vertex coloring \(f_0\) has finite distance at least \(\alpha n\), where \(n=|V(G)|\). For a uniformly random proper vertex coloring \(f:V(G)\to\{0,\ldots,d+1\}\),
\[
                  \Pr\bigl(\delta_{d+2}(G,f)<\alpha n\bigr)\le e^{-\beta n}.
\]
\end{theorem}
\begin{proof}
Fix a single \(d\)-regular bipartite piece of girth at least \(g\) from Lemma~\ref{lem:algebra} and use copies throughout. We give the exact distances and identify bounded subgraphs on which one fixed local prescription already fails.

\emph{Even \(d\ge6\).}
Subdivide each edge of a connected \(d\)-regular bipartite graph of arbitrarily large order and girth at least \(g\) once. Use this subdivision as \(S\), its original vertices as \(Y\), and its new vertices as \(Z\). Such inputs exist by increasing the girth in Lemma~\ref{lem:algebra}. Here \(m_z=d/2-1\). By~\eqref{eq:one} the distance is
\[
                        |Y|+(d/2-3)|Z| .
\]
At a center take its incident links and the full lobes at their other ends. With the indicated vertex colors each lobe needs at least two spokes of colors \(0,1\), one per piece. Hence if the coloring extends on this subgraph, both colors are used at each apex, which itself has color 2. All \(d\) links at the center must then use the \(d-1\) remaining colors, an impossibility.

\emph{Odd \(d\ge5\).}
Start with a connected \((d-2)\)-regular bipartite graph of girth at least \(g\) on \(a\) vertices, with \(a\) arbitrarily large. Give each vertex two private neighbors. These \(3a\) vertices form \(Y\), with just the base edges and the added edges in \(S[Y]\). Give each private neighbor \(d-1\) new leaves in \(Z\), with \(m_z=(d-1)/2\). The original \(a\) vertices cover all edges of \(S[Y]\), and matching each to a private neighbor shows \(\nu(S[Y])=a\). Thus the distance is
\[
                      a+2a(d-1)\big((d-1)/2-2\big).
\]
At each base vertex take the two private neighbors, their lobes and all joining edges. As before, all links at each private neighbor must use the \(d-1\) colors outside \(\{0,1,2\}\), exhausting them. The edge back to the base vertex is forced to have color 2 since its endpoints have colors 0 and 1. The two forced edges meet.

\emph{Random prescriptions.}
In both constructions \(n\) is a fixed multiple of the base order and each indicated subgraph lies within a fixed radius \(r\) of its base vertex. Greedily select base vertices at pairwise distance greater than \(2r+3\) in \(G\). At most \(\sum_{i=0}^{2r+3}d^i\) candidates are removed at each step, so there are \(L\ge c n\) selected subgraphs for some \(c>0\). Enlarge each by all its neighbors. The enlarged sets are disjoint and have no edges between them. Their sizes are bounded by a constant \(B\).

Condition on the coloring outside the enlarged sets. Under the uniform law their colorings are now independent. On each original subgraph we can prescribe \(f_0\), since it has no neighbor outside the enlargement. Color the added vertices greedily, respecting the exterior as well. At most \(d\) colors are forbidden at each step. Thus the conditional probability of agreement on the original subgraph is at least \(p=(d+2)^{-B}\).
If \(X\) counts agreements, then
\[
 \Pr(X<pL/2)\le 2^{pL/2}\mathbb E\,2^{-X}
      \le 2^{pL/2}(1-p/2)^L\le \exp\bigl(-(1-\log 2)pL/2\bigr)
\]
both conditionally and after averaging. Every agreement forces a change inside a different subgraph. Taking \(\alpha=pc/2\) and \(\beta=(1-\log 2)pc/2\) proves the claim.
\end{proof}

\Needspace{8\baselineskip}
\section{When the optimal vertex partition is forced}\label{sec:unique}

The preceding obstructions depend on a choice of vertex partition. To obstruct every optimal partition we add centers that are forced to receive the same color. In a three-coloring, two adjacent common neighbors suffice to force this agreement. A clique of \(k-1\) common neighbors will play the same role for \(k\) colors.

\paragraph{Three vertex colors.}
Let \(d=2s\ge12\), and put \(p=\lfloor s/2\rfloor\). Index the shores of \(K_{d,d}\) by \(0,\ldots,d-1\). Take the index intervals
\[
 S_0=\{0,\ldots,s-1\},\quad S_1=\{s-p,\ldots,2s-p-1\},\quad
 S_2=\{s,\ldots,2s-1\}.
\]
For \(j=0,2\) replace each diagonal \(a_i b_i\), \(i\in S_j\), by two spokes through \(z_j\). For \(j=1\) use \(a_i b_{\sigma(i)}\), where \(\sigma\) is cyclic successor within \(S_1\), with common center \(z_1\). The deleted matchings are edge-disjoint. The graph \(F_d\) is simple, \(d\)-regular and of order \(2d+3\). Its edge count exceeds \(d(d+1)\), so \(d\) matchings cannot cover it.

Each of \(S_0\cap S_1\) and \(S_1\cap S_2\) contains at least three indices. In each overlap choose \(a_i\) and a surviving adjacent \(b_j\) with both indices there. This is possible since each \(a_i\) lost at most two cross edges. These vertices are adjacent common neighbors of the corresponding centers, forcing \(z_0,z_1,z_2\) to have one color. Every original vertex sees a center. The surviving bipartite core has minimum degree at least \(d-2>d/2\), so any two same-shore vertices have a common neighbor and the core is connected. It must use the other two names, one on each shore. The indicated partition is proper, and the adjacent common neighbors form a triangle with a center. This proves unique three-colorability.

Fix any labeling of this partition by \(0,1,2\) on the shores and the centers. With \(d+2\) colors the matching capacities of these three names are at most \(3,3,d\). For the first two, all eligible edges meet a center. For the third, only the \(2d\) original vertices remain. Each of the \(d-1\) unused names covers at most \(d+1\) edges. The resulting lower bound in Lemma~\ref{lem:edits} is therefore
\begin{equation}\label{eq:triple}
    |E(F_d)|-\big(3+3+d+(d-1)(d+1)\big)=d/2-5 .
\end{equation}
This is positive for every even \(d\ge12\). A total coloring with only three names on vertices would induce the unique partition and violate this bound for its own labeling.

For the upper bound, every proper three-coloring of a simple graph of maximum degree \(d\) extends to a total coloring with \(d+3\) names. Use a \((d+1)\)-edge coloring, whose elementary proof is recalled in the appendix. Keep \(d\) of its matching classes in colors disjoint from the three vertex names. Give each edge of the last matching the third vertex name absent from its endpoints. This extension attains the restricted minimum \(d+3\). The same edge-color bound and the edge count above give \(\chi'(F_d)=d+1\).

\paragraph{Any fixed number of vertex colors.}
Make \(k-2\) independent groups of centers, initially of size three. If their total is even, add a fourth center to the last group. Write \(h_j\) for the group sizes and \(H\) for the resulting odd total. Join different groups completely. Choose any multiple \(d\) of six with \(d\ge12(H+1)\), and put \(s=(d-H-1)/2\). On the cyclic index set of \(K_{d,d}\) take three intervals of length \(s\) starting at \(0,d/3,2d/3\). They cover the index set. Two successive intervals overlap in \(s-d/3=(d-3H-3)/6>H\) indices.

Every group has one center of each interval type \(0,1,2\), and a fourth center repeats type 1. Number all centers \(x=0,\ldots,H-1\). For center \(x\), replace the matching that takes each \(a_i\) in its interval to the \(b\)-index \(x\) steps ahead in that interval's cyclic order by pairs of spokes through \(x\). The difference of indices modulo \(d\) is \(x\) or \(x-s\). As \(H<s\) and \(H<d-s\), these two ranges are disjoint modulo \(d\), and either difference determines \(x\). The matchings for distinct centers are therefore edge-disjoint. Each original vertex retains degree \(d\). A center in group \(j\) has degree \(2s+H-h_j=d-1-h_j\). The sum of all deficits from \(d\) is
\begin{equation}\label{eq:deficit}
                  L=\sum_j h_j(h_j+1)\le5H .
\end{equation}

To prove uniqueness, compare in a group its centers of types 0 and 1, then of types 1 and 2, and the two copies of type 1 when present. Their common interval overlap has more than \(H\) indices, so it contains the indices of a surviving edge \(a_i b_j\), since at most \(H\) cross neighbors were lost at \(a_i\). From each other group take its center of the first type in the comparison. These \(k-3\) centers and \(a_i,b_j\) form a \((k-1)\)-clique adjacent to both compared centers. This forces agreement within each group and also exhibits a \(k\)-clique after adjoining one compared center. Different groups have distinct colors. Each original vertex sees every group, and the cross graph has minimum degree at least \(d-H>d/2\). As above, it is connected and forces the two remaining names on its shores. Conversely, the shores and the groups do form a proper \(k\)-coloring. The graph is connected and uniquely \(k\)-colorable.

Its order \(n=2d+H\) is odd, and its edge count is \(d(n-1)/2+(d-L)/2>d\lfloor n/2\rfloor\). The edge-color bound in the appendix gives Class~2. Relative to any labeling of the unique partition, the two shore names each admit at most \(H\) edges under the original vertex coloring, since every eligible edge meets a center. The other \(d\) names each admit at most \((n-1)/2\). By Lemma~\ref{lem:edits}, any \((d+2)\)-total coloring must change at least
\[
             \frac{d-L}{2}-2H \ \ge\ \frac{d-9H}{2}>0
\]
vertices. Using only \(k\) vertex names would again induce an optimal partition, contradicting the bound for that very labeling. Since \(H\le3(k-2)+1\), this proves Theorem~\ref{thm:pins}(c).

\paragraph{How many colors must appear on vertices?}
For \(G_d\) an exact vertex-palette result is known \cite[Theorem 5]{cores}. We give a counting bound that also works when the optimal partition is unique.

\begin{proposition}\label{prop:palette}
In the construction with \(H\) centers, every \((d+2)\)-total coloring uses at least
\[
                      \frac{d-L-2(H-1)}{3H+1}
\]
different colors on vertices. For \(F_d\) it uses at least \((d-4)/8\).
\end{proposition}
\begin{proof}
Let \(r=(H-1)/2\) and let \(a_i,b_i'\) count the vertices of color \(i\) on the two shores. Write \(\ell\) for the number of colors used on vertices and \(U\) for the largest number of cross neighbors lost by an original vertex. A color appearing on both shores occurs at most \(U\) times on either, since the vertices carrying it form an independent set. Thus
\[
             \sum_i\max\{a_i,b_i'\}=2d-\sum_i\min\{a_i,b_i'\}\ge2d-U\ell .
\]
A color unused on vertices covers at most \(d+r\) edges. A used color covers at most \(d-\max\{a_i,b_i'\}\) cross edges and at most \(H\) others. Summing gives
\[
 d(d+r)+(d-L)/2=|E|\le(d+2)(d+r)-2d+(U+H-r)\ell .
\]
Take \(U\le H\) in general, and \(H=3\), \(L=0\), \(U=2\) for \(F_d\).
\end{proof}

Thus for each fixed \(k\) the required vertex palette grows linearly in \(d\). We next exhibit total colorings attaining the edit bound for the regular family and a sharpened bound for the grouped family.

\subsection{Attaining the capacity bound}\label{sec:sharp}

Put \(p=k-2\), counting \(F_d\) as one group of size three with \(L=0\). The color of group \(j\) must miss its entire group under the original prescription, losing \(\lfloor h_j/2\rfloor\) edges from the matching bound \((n-1)/2\). This extra loss gives a sharp bound.

\begin{theorem}\label{thm:sharp}
For every optimal vertex coloring \(f_0\) of either construction,
\begin{equation}\label{eq:optimal}
  \delta_{d+2}(G,f_0)\ \ge\ 
  M:=\frac{d-L}{2}-2H+\sum_{j=1}^{p}\left\lfloor h_j/2\right\rfloor .
\end{equation}
Equality holds for \(F_d\) at every even \(d\ge12\), giving \(d/2-5\), and for the grouped construction at every multiple of six with \(d\ge14(H+1)\). In these ranges one can make all \(M\) changes on a single shore.
\end{theorem}

As in~\cite[Section 2]{cores}, an edge to a temporary vertex \(w\) will supply a new vertex color. To change exactly \(M\) vertices, we reserve the shore colors and use \(O(k)\) further rounds to leave two regular bipartite graphs. The difficulty is to place the centers and \(w\) on specified sides in each half. Density between the shores lets us fill the missing degrees.

\begin{lemma}\label{lem:split}
Let a \(2b\)-regular graph have independent sets \(A,B\) of size \(d\) each and \(2c\) further vertices, with \(A,B\) disjoint. Suppose the graph \(Q\) of \(A,B\) edges has minimum degree at least \(d/2+c\). Partition the edges outside \(Q\) into two parts, each giving degree \(b\) at every further vertex. In each part suppose that the further vertices can be placed \(c\) on each side of \(A,B\) so that all its edges cross. The placements may differ. Then the two parts can be completed with the edges of \(Q\) to two \(b\)-regular bipartite graphs.
\end{lemma}
\begin{proof}
Write \(r(v)\) for the degree still needed in the first part at \(v\in A\cup B\), and use sums for sets. Counting the two sides gives \(r(A)=r(B)\). Each part contributes at most \(c\le b\) incident edges at \(v\), since \(2c\le d/2+c\le\delta(Q)\le\min\{d,2b\}\). Thus \(r(v)\ge0\) and
\(|2r(v)-d_Q(v)|\le c\).
For \(X\subseteq A,\ Y\subseteq B\) let \(u=\min\{|X|+|Y|,2d-|X|-|Y|\}\). The cut of \(X\cup Y\) in \(Q\) has size at least
\(u(d/2+c)-2(u^2/4)\ge cu\), by counting degrees on its smaller side. Since the total degrees and the total demands agree across the shores, we may sum the discrepancy bound on either side of the cut. Using the smaller side gives
\[
  2(r(X)-r(Y))\le d_Q(X)-d_Q(Y)+cu\le 2e_Q(X,B\setminus Y).
\]
The last step adds the cut size to the difference of the two degree sums.

Choose as many edges of \(Q\) as possible subject to the upper bounds \(r\). If a vertex of \(A\) falls short, start there and follow unchosen edges from \(A\) and chosen ones from \(B\). Let \(X,Y\) be the reachable sets on the respective shores. Every vertex of \(Y\) is full, since otherwise we could switch along an augmenting path. All edges from \(X\) to \(B\setminus Y\) are chosen and no chosen edge joins \(Y\) to \(A\setminus X\). Thus \(r(X)>r(Y)+e_Q(X,B\setminus Y)\), a contradiction. The chosen edges complete the first part, and the others complete the second.
\end{proof}

The degree condition is sharp for prescribed parts. For \(c\ge1\) set \(m=2c-1\), \(d=2m\), \(b=m\). Split each shore into two \(m\)-sets indexed by \(1,2\). In \(Q\) take both complete pairs \(A_i,B_i\) and a \((c-1)\)-regular graph between each \(A_i,B_{3-i}\), using disjoint perfect matchings. Thus \(\delta(Q)=d/2+c-1\). In the first part join \(c\) extra vertices to all of \(A_1\) and the other \(c\) to all of \(B_2\). In the second join the first \(c\) to \(B_1\) and the rest to \(A_2\). The graph is \(2b\)-regular and both placements work. But \(r(B_1)-r(A_1)=mc\), whereas only \(m(c-1)\) edges join \(B_1\) to \(A_2\).

\Needspace{7\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Call the shore colors \(X,Y\), respectively, and the group colors \(\gamma_j\). As in~\eqref{eq:triple}, each shore color has capacity at most \(H\). The other \(d\) colors have total capacity at most \(d(n-1)/2-\sum_j\lfloor h_j/2\rfloor\), proving~\eqref{eq:optimal}.

\emph{Reserving the shore colors.}
Choose a matching \(T\) of \(M\) cross edges. In \(F_d\) use indices outside \(S_1\) on both shores. There the only cross edges missing are the diagonal, and a cyclic shift supplies \(s\) edges. In the grouped construction the cross graph has minimum degree greater than \(d/2\), so it has a perfect matching by Hall's theorem. Each center has \(s\) neighbors on each shore and \(M\le s-H\). Indeed \(M=s-5\) in \(F_d\), while in the grouped case \(L\ge4H\) and \(\sum_j\lfloor h_j/2\rfloor\le H/2\). We can therefore choose, greedily and outside \(T\), one spoke from every center to each shore, with all their shore ends distinct.

Use \(X\) on \(T\) and the chosen spokes to \(B\), and \(Y\) on the chosen spokes to \(A\). Remove all these edges and join \(w\) to their shore ends. Now \(w\) has \(a=M+H\) neighbors on each shore, and each shore vertex has degree \(d\). We must edge-color this graph with the \(d\) colors other than \(X,Y\), avoiding \(\gamma_j\) at group \(j\). Once this is done, remove \(w\) and give each \(A\)-end of \(T\) the color of its former edge to \(w\). These colors are missing at their recipients and will be distinct from all group colors, since in both constructions \(w\) will miss every \(\gamma_j\). This gives exactly the required total coloring.

\medskip
\noindent\emph{The regular graph \(F_d\).}
Here \(a=s-2\). Use \(\gamma_1\) on a perfect matching between the shores. In one further color take a spoke from \(z_0\) to \(B\) and one from \(z_2\) to \(A\), and match the remaining shore vertices across. These choices are possible by Hall's theorem. Each shore vertex lost at most two cross edges including \(T\), so the two bipartite graphs to be matched have minimum degrees at least \(d-2\) and \(d-4\) on shores of sizes \(d\) and \(d-1\), respectively.

Remove the two color classes and add temporary edges \(wz_0,wz_2\). The graph is now \((d-2)\)-regular. In particular \(w\) has degree \(2(s-2)+2\), and the added edges restore the degrees lost at \(z_0,z_2\) in the second round. In the first part place \(z_0,z_2\) with \(A\), and \(w,z_1\) with \(B\). Of the edges joining these four vertices to \(A\cup B\), take precisely those that cross this partition. Add \(wz_0\) to this part. In particular \(z_0\) has \(s-2\) spokes to \(B\) and \(w\) has \(s-2\) edges to \(A\). All four additional vertices have degree \(s-1\) in this part. The edges still unassigned outside the cross graph, including \(wz_2\), cross after reversing the placements of all four vertices. Since the cross graph has minimum degree at least \(d-4\ge d/2+2\), Lemma~\ref{lem:split} applies. Factor both parts into perfect matchings, give them distinct remaining colors and discard the two temporary edges.

\medskip
\noindent\emph{The grouped construction.}
Write \(\epsilon=1\) if a group has size four and \(0\) otherwise. Thus \(H=3p+\epsilon\), \(L=12p+8\epsilon\), and the sum of the floors in~\eqref{eq:optimal} is \(p+\epsilon\). Set
\[
           R=d-2a=16p+8\epsilon\le \tfrac{11}{2}(H+1).
\]
To leave degree \(2a\) everywhere, use \(R\) colors, including all \(p\) group colors, without touching \(w\). We describe which centers are idle in each of these rounds. In round \(\gamma_j\) leave group \(j\) idle. If it has size four, also leave one center of another group idle, so the number of idle centers is odd. Write \(\epsilon_x=1\) for this extra center if present, and \(\epsilon_x=0\) otherwise.

In each of the other \(R-p\) rounds leave just one center idle. Give center \(x\) of group \(j\) exactly \(h_j+2-\epsilon_x\) such rounds. This is possible since the sum is \(L+H-\epsilon=R-p\). Assign all edges between centers greedily to these \(R-p\) rounds, avoiding idle endpoints and previously assigned incident edges. Each endpoint excludes at most
\((h_j+2)+(H-h_j-1)=H+1\) rounds, and \(R-p>2(H+1)\).

\Needspace{9\baselineskip}
The remaining active centers in each round must play spokes. Their number is even, since \(H\) and the number idle are odd. Each center in group \(j\) is idle \(h_j+3\) times in all, so requires a spoke in exactly
\[
                  R-(h_j+3)-(H-h_j)=R-H-3=2(s-1-a)
\]
rounds. Form the bipartite incidence graph of these requirements between centers and rounds. All degrees are even, so alternating along an edge partition into even cycles splits the requirements equally between the two shores at every center and in every round. Choose the actual spokes greedily. At each choice a center still has at least \(a+1>H\) available neighbors on the required shore before we exclude the vertices already used in that round.

Complete each round by a matching across the unused shore vertices. The two sets have the same size, and the remaining cross graph on them has minimum degree at least
\[
                   d-H-1-(R-1)-(H-1)/2\ge d/2 .
\]
Indeed at most \(H\) neighbors were lost in the construction, at most one in \(T\), at most \(R-1\) in earlier rounds, and at most \((H-1)/2\) vertices per shore are occupied by spokes. We used \(d\ge14(H+1)\) and the bound on \(R\). Thus Hall's theorem applies.

Each round has covered both shores completely. After these rounds every vertex has degree \(2a\), every center and \(w\) has \(a\) edges to each shore, and all edges between centers are gone. Place half the \(H+1\) extra vertices on each side, then reverse the placements for the second part. In each part take the edges from the extra vertices to the opposite shore. The remaining cross graph has minimum degree at least \(2a-(H+1)\ge d/2+(H+1)/2\). Apply Lemma~\ref{lem:split} and factor both parts as before. This uses the last \(2a\) colors.
\end{proof}

\Needspace{14\baselineskip}
\section{Finite certificates}\label{sec:finite}

For a girth-eight instance of Theorem~\ref{thm:pins}(b), take a finite-field incidence graph of Wenger type~\cite{wenger}. Its point and line sets are copies of \(\F_7^3\). A point \((a,b,c)\) and a line \((x,y,w)\) are adjacent when
\begin{equation}\label{eq:field}
                         b+y=ax,\qquad c+w=ax^2 .
\end{equation}
Fixing \(x-a\) gives a perfect matching. In the full graph a two-step move between points on a line of first coordinate \(x\) adds a multiple of \((1,x,x^2)\). The three vectors for \(x=0,1,2\) span \(\F_7^3\), so the graph is connected. Two distinct points on a common line have distinct first coordinates, whose difference together with the difference in \(b\) determines \(x\). This excludes a 4-cycle. On a 6-cycle the successive lines have three distinct first coordinates \(x_i\), since lines through a point have distinct first coordinates. The successive nonzero differences \(s_i\) in the point coordinate \(a\) would satisfy \(\sum_i s_i x_i^j=0\) for \(j=0,1,2\). The Vandermonde determinant is nonzero. Thus the girth is at least eight.

At \(d=7\) each lobe uses three 686-vertex pieces and one apex. Two adjacent centers have six lobes each, as in Figure~\ref{fig:tree}. This gives \(2+12(3\cdot686+1)=24\,710\) vertices and exact edit distance 12. Dropping direction \(x-a=6\) gives the smaller even-degree example in Table~\ref{tab:certificates}.

\begin{table}[htbp]
\centering
\caption{Finite certificates. Capacity counts use one fewer round than the optimum. Distances count vertex edits with all edges free and a palette of \(d+2\).}\label{tab:certificates}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Graph or orientation & Vertices & Edges & Certified value\\
\midrule
\(G_4\), one absence          & 9 & 18 & capacity 17, optimum 7 rounds\\
\(G_6\), disjoint absences    & 13 & 39 & capacity 38, optimum 9 rounds\\
Line graph of \(G_2\)         & 5 & 5 & kernels on all \(32\) offers\({}^{*}\)\\
Line graph of \(G_4\)         & 18 & 54 & kernels on all \(262\,144\) offers\({}^{*}\)\\
\addlinespace
Girth 8, \(d=6\)              & \(2\,059\) & \(6\,177\) & distance 1\\
Girth 8, \(d=7,\ h=2\)        & \(24\,710\) & \(86\,485\) & distance 12\\
Girth 4, \(d=7,\ h=4\)        & 950 & \(3\,325\) & distance 22\\
Girth 4, \(d=9,\ h=4\)        & \(2\,194\) & \(9\,873\) & distance 60\\
\addlinespace
\(F_d,\ d=12,14,\ldots,28\) & \(2d+3\) & \(d(2d+3)/2\) &
                 distances \(1,2,\ldots,9\)\\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize\({}^{*}\)An offer is a subset of the original games, equivalently of the line-graph vertices.}
\end{table}

\Needspace{10\baselineskip}
The general results above have analytic proofs. The certificate verifier computes round capacities on \(G_4,G_6\) by branching on the mate, if any, of one vertex. It checks their schedules and connectivity, and tests the two dense constructions at their first obstructed even degrees at \(t=2,3,5\). Among singleton assignments in \([d+2]\) up to color permutation, all 51 on \(G_2\) extend in four rounds and all 623 proper ones on \(G_4\) extend in six. Greedily filling empty or out-of-palette prescriptions only adds restrictions. Properness can be retained since each vertex has at most \(d\) neighbors. Thus \(G_4\) and \(G_6\) are the first respective counterexamples within this even-degree family.

For each offer in the two small orientations the verifier checks kernel independence and absorption. It also tests all 512 tree offers with three choices of lobe offers on a 5-regular graph with two centers. Here each apex uses two deletions in one \(K_{5,5}\) as in Lemma~\ref{lem:apex}. Breadth-first searches in a bipartite piece and its subdivision give the listed girths, since every cycle of the assembled graph lies in one such subdivided piece. Each total coloring is checked for vertex, edge and incidence conflicts.

For \(F_d\) the certificates specify the vertex edits and one color per edge in lexicographic endpoint order. They attain the bound \(d/2-5\) in~\eqref{eq:triple} at all nine degrees. A second program constructs the colorings of Theorem~\ref{thm:sharp} directly and checks all conflicts and edit counts. It tests the even degrees 12 through 40 for \(F_d\), and the least multiple of six at least \(14(H+1)\) for each \(3\le k\le8\) in the grouped construction.

\paragraph{Formalization and verification.}
All analytic results have a complete zero-hypothesis formalization in Lean~4.35.0 with Mathlib (51 files, 17\,342 lines, 84 audited targets): Theorems~\ref{thm:one}--\ref{thm:sharp} including the odd boundary cases \(d\ge2t+1\) and \(d\ge4t+1\) of Theorem~\ref{thm:girth}, Propositions~\ref{prop:join} and~\ref{prop:palette}, Lemmas~\ref{lem:rounds}, \ref{lem:apex}, \ref{lem:algebra}, \ref{lem:edits}, and~\ref{lem:split} (with sharpness), Corollary~\ref{cor:transition}, the offline--online inequality, and Appendix~\ref{sec:fan}. Every exported theorem has a native \texttt{rfl} specification gate, zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}, using only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Quadruple-kernel replay via \texttt{lake --wfail build}, \texttt{leanchecker}, \texttt{leanchecker-paranoid}, and \texttt{nanoda\_bin} checks 22\,264 declarations with zero errors; the finite certificates are checked separately in Python.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\Needspace{22\baselineskip}
\appendix
\section{Vizing's edge-color bound}\label{sec:fan}

We recall the fan argument for Vizing's bound~\cite{vizing}. In a simple graph of maximum degree \(d\) with all edges except \(xy_1\) properly colored from \(d+1\) colors, every vertex misses at least one color. We can insert \(xy_1\), allowing recoloring. Grow a sequence of distinct neighbors \(y_1,\ldots,y_k\) of \(x\) by appending a neighbor whose edge at \(x\) has a color missing at the last vertex of the sequence. Stop when no new neighbor can be appended. A \emph{rotation} up to \(y_i\) moves the color of \(xy_{j+1}\) to \(xy_j\) for \(1\le j<i\), leaving \(xy_i\) blank. Each moved color was missing at its receiving vertex, and the colors used at \(x\) are preserved. Thus a color missing at both \(x\) and \(y_i\) completes this rotation.

Choose a color \(\alpha\) missing at \(x\) and a color \(\beta\) missing at \(y_k\). If \(\beta\) is missing at \(x\), rotate up to \(y_k\) and finish. Otherwise \(x\) uses \(\beta\) on some \(xy_j\) with \(2\le j\le k\), by maximality of the sequence. Thus \(\beta\) is missing at \(y_{j-1}\) as well. Interchange \(\alpha\) and \(\beta\) on their alternating path from \(x\). This frees \(\beta\) at \(x\). The path can meet at most one of the two distinct vertices \(y_{j-1},y_k\), since both lacked \(\beta\) and \(x\) itself is an endpoint.

If it misses \(y_{j-1}\), rotate the prefix ending there and use \(\beta\). All colors moved in this prefix are different from \(\alpha,\beta\). If the path meets \(y_{j-1}\), it ends there, so \(\alpha\) is now missing there and \(\beta\) is still missing at \(y_k\). The only recolored edge of the sequence is \(xy_j\), whose new color \(\alpha\) is available at \(y_{j-1}\). Rotate to \(y_k\) and use \(\beta\). This proves the insertion claim. Starting with no edges and inserting them one by one gives Vizing's bound.

\end{document}